\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,unicode]{hyperref}
\usepackage{bookmark}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dd}{\mathrm d}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title[Symmetry and vertical null directions]{Reflection symmetry and vertical null directions in five-body central configurations}
\author{Kefeng Liu}
\address[Kefeng Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{kefengliu@cqut.edu.cn}
\author{Yangshanshan Liu}
\address[Yangshanshan Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{lyss6133@126.com}
\date{\today}
\makeatletter
\@ifundefined{subjclassname@2020}{\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}}{}
\makeatother
\hypersetup{pdfauthor={Kefeng Liu and Yangshanshan Liu},pdftitle={Reflection symmetry and vertical null directions in five-body central configurations}}
\begin{document}
\begin{abstract}
We study two questions of Albouy, Cabral and Santos for pair forces of magnitude proportional to $r^{1-A}$. For every $A>0$, a noncollinear planar central configuration of five positive masses has only the two infinitesimal tilts in its centered vertical kernel. A geometric argument gives stress rank at least two for all noncollinear planar central configurations of $n\ge5$ positive masses. For five equal masses in affine dimension three, we prove that a reflection interchanges exactly two bodies for every $A>0$. In the plane we deduce reflection symmetry for five equal masses near $A=3$ from the Newtonian classification and nondegeneracy results of Moczurad and Zgliczy\'nski.
\end{abstract}
\maketitle

\section{Introduction}
Consider $n$ bodies of positive masses $m_i$ at distinct positions $q_i$ in a Euclidean space. With $r_{ij}=|q_i-q_j|$, $M=\sum_i m_i$ and $c=M^{-1}\sum_i m_iq_i$, the equations of motion are
\[
 \ddot q_i=\sum_{j\ne i}m_jr_{ij}^{-A}(q_j-q_i),\qquad A>0.
\]
Thus the magnitude of the pair force is proportional to $r^{1-A}$. The Newtonian problem has $A=3$ and the logarithmic potential has $A=2$. Our convention is $A=-2a$ in the notation of Albouy, Cabral and Santos~\cite{ACS12}. A \emph{central configuration} satisfies
\begin{equation}\label{cc}
 \sum_{j\ne i}m_j r_{ij}^{-A}(q_i-q_j)=\lambda(q_i-c)
 \qquad (1\le i\le n).
\end{equation}
Such configurations generate homothetic motions and, in the plane, relative equilibria. Pairing with $m_i(q_i-c)$ and summing gives $\lambda\sum_i m_i|q_i-c|^2=\sum_{i<j}m_im_jr_{ij}^{2-A}>0$. Dilation by $t>0$ multiplies $\lambda$ by $t^{-A}$. We translate and rescale throughout so that $c=0$ and $\lambda=M$. In affine dimension $d$ we identify shapes under $O(d)$ and permutations of equal masses. A reflection is a nonidentity orthogonal map of the affine span fixing a hyperplane pointwise. It is a symmetry if it permutes the bodies and preserves their masses.

\subsection*{A geometric rank bound}
The symmetric stress matrix $\Omega$ has zero row sums and off-diagonal entries $m_i m_j(1-r_{ij}^{-A})$. Its kernel contains the constant column and all coordinate columns. For a planar configuration viewed in $\R^3$, it also describes the vertical second variation of the potential at fixed center of mass and inertia. For a noncollinear configuration, tilting the plane gives two independent null directions.

\begin{thm}\label{vert}
Let $A>0$ and let the masses be positive. In a noncollinear planar central configuration with $n\ge5$, the stress has rank at least two. For $n=5$ the rank is exactly two and the centered vertical kernel consists precisely of the two infinitesimal tilts.
\end{thm}

Problem~17 of \cite[p.~374]{ACS12} asks whether there can be an additional vertical null direction for five bodies. At $A=3$, Albouy and Fernandes~\cite[Thm.~1.2]{AF24} proved that the full vertical kernel consists of translations and tilts. Fixing the center of mass removes the translation. Albouy and Jiexin Sun~\cite[Thm.~1.1]{AS25} proved the stronger spectral inequality that gives negative definiteness modulo tilts. Section~\ref{stress} relates the two conventions. Our proof for general $A>0$ determines the kernel without determining the signs of the two nontrivial modes.

The key is Proposition~\ref{obstruction}. In the rank-one case the signs of an affine dependence order the distances within and between two sets of points. A diameter bound in the intersection of two disks handles two sets of size at least two. If one set is a singleton, an angle estimate at a single vertex bounds the size of the other set. Both arguments use only the strict decrease of $r^{-A}$ in passing from products to distances.

\subsection*{A repeated coordinate and a reflection}
Problem~13 of \cite[p.~373]{ACS12} asks whether every Newtonian central configuration of five equal masses is symmetric. Moczurad and Zgliczy\'nski proved reflection symmetry by classifying the planar and the spatial configurations \cite[Thm.~1]{MZ19}, \cite[Thm.~1]{MZ20}. In affine dimension three we give a direct proof valid for every $A>0$. We take the common mass to be one, which divides both sides of the normalized equations by the same constant.

\begin{thm}\label{sym}
For five unit masses in a central configuration of affine dimension three and $A>0$, the stress has the form $\Omega=zz^T$ with $z\ne0$. Two entries of $z$ coincide. Consequently a reflection interchanges two bodies and fixes each of the other three.
\end{thm}

The columns annihilated by $\Omega$ now force rank at most one. The vector $z$ of affine dependence coefficients is a Gale vector. In the row equations \eqref{row}, each term has weight $z_j$, and only off-diagonal products $z_i z_j$ enter the squared-distance function. Section~\ref{space} excludes five distinct entries by a second divided difference when three or four entries have the same sign, and by a two-row estimate in the remaining case. The proof applies to convex and nonconvex configurations alike. In the convex case, the diagonal criterion of Albouy, Fu and Shanzhong Sun~\cite[Thm.~6.1]{AFS08} already gives symmetry for all $A>0$.

\begin{cor}\label{near}
There exists $\eta>0$ such that every planar central configuration of five equal masses with $|A-3|<\eta$ has a reflection symmetry in its affine span.
\end{cor}

This is a continuation consequence of the computer-assisted planar results of \cite{MZ19}. It uses nondegeneracy for motions \emph{within} the plane, a separate input from Theorem~\ref{vert}. Section~\ref{planecont} proves that one interval works for all shapes. The argument gives no explicit value of $\eta$.

\section{Stress and the vertical second variation}\label{stress}

Write $\one$ for the constant column and define a real symmetric matrix $\Omega$ by
\begin{equation}\label{omega}
 \Omega_{ij}=-m_im_j(r_{ij}^{-A}-1)\quad (i\ne j),\qquad
 \Omega\one=0 .
\end{equation}
The central configuration equations in our normalization give $\Omega q=0$ coordinate by coordinate. In affine dimension $d$ these columns and $\one$ are independent in coordinates on the span. Thus
\begin{equation}\label{rank}
 \rk\Omega\le n-d-1 .
\end{equation}

For planar coordinates $q_i=(x_i,y_i,0)$ set $I=\sum_i m_i|q_i|^2$. Take $U_A(r)=r^{2-A}/(A-2)$ for $A\ne2$ and $U_2(r)=-\log r$, so $U_A'(r)=-r^{1-A}$. By \eqref{cc}, the function
\[
 \Phi_A(q)=\frac M2 I(q)+\sum_{i<j}m_im_j U_A(r_{ij})
\]
is stationary at $q$. On the tangent space to the centered inertia sphere its Hessian represents the second variation of the potential restricted to that sphere. A vertical velocity $(0,0,h_i)$ satisfies the linearized inertia constraint automatically. Write $m=(m_i)_{i=1}^n$ for the mass column. Centered vertical velocities have $h\in E=m^\perp$. For these velocities,
\begin{align*}
D^2\Phi_A[h,h]
 &=M\sum_i m_i h_i^2-\sum_{i<j}m_im_j r_{ij}^{-A}(h_i-h_j)^2\\
 &=-\sum_{i<j}m_im_j(r_{ij}^{-A}-1)(h_i-h_j)^2
 =-h^T\Omega h .
\end{align*}
Reflection in the original plane makes the mixed terms with planar velocities zero. The kernel of the restricted bilinear form is $E\cap\ker\Omega$. Indeed, if $\Omega h$ is orthogonal to $E$ it is proportional to the mass column, and its entries sum to zero. The proportionality factor therefore vanishes. Membership in this kernel means vanishing against \emph{every} vertical test vector.

For a noncollinear planar configuration $x,y\in E$ are independent and generate the two tilts. Since $\one\notin E$ and $\Omega\one=0$,
\begin{equation}\label{defect}
 \dim\big((E\cap\ker\Omega)/\operatorname{span}\{x,y\}\big)
 = n-3-\rk\Omega .
\end{equation}
For five bodies, an additional null direction requires rank zero or one.

\subsection*{Comparison with the Newtonian spectrum}
In the row-vector convention of \cite{AF24,AS25}, let $Z$ have off-diagonal entries $-m_i r_{ij}^{-3}$ and zero column sums. Put $D=\diag(m_i)$ and $\check Z=Z-M\mathrm{Id}+m\one^T$. At $A=3$,
\[
 \Omega=\check ZD=ZD-MD+mm^T,\qquad
 h^T\Omega h=h^T ZD h-Mh^TDh\quad(h\in E).
\]
Thus the vertical splitting and shifted matrix of \cite[Props.~1.5--1.6 and Def.~2.5]{AF24} give the same kernel test. We follow the numbering of the preprint version of \cite{AF24}. Its Theorem~1.2 gives the five-body kernel directly. By \cite[Prop.~1.4]{AF24}, a limit from higher affine dimension would have an additional vertical null direction. Hence no sequence of nonplanar five-body central configurations can converge to such a planar configuration, as stated in \cite[Thm.~1.1]{AF24}.

Right multiplication by $Z$ on rows is self-adjoint for the mass inner product because $ZD$ is symmetric. For five noncollinear planar bodies the eigenvalues in \cite[Thm.~1.1]{AS25} are a simple zero, a double $M$, and two values strictly greater than $M$. The displayed identity therefore makes $-h^T\Omega h$ negative on the mass-orthogonal complement of $x,y$ in $E$, away from zero. A rank calculation alone gives no such sign information.

\subsection*{The rank-one sign}
The following argument gives the sign in the Dziobek representation. Compare \cite[\S2, Lemma~4.1 and (4.3)]{AFS08} in affine dimension $n-2$ and \cite[Prop.~4.5]{AF24} for Newtonian rank one.

\begin{lemma}\label{sign}
If $\Omega$ has rank one, then $\Omega=zz^T$ with
\[
 \sum_i z_i=0,\qquad \sum_i z_iq_i=0,\qquad
r_{ij}^{-A}=1-s_is_j\quad(i\ne j),\qquad s_i=z_i/m_i .
\]
Consequently two nonzero stress coordinates of the same sign give a distance greater than one, and opposite signs give a distance less than one. A body with zero stress coordinate is at distance one from every other body.
\end{lemma}
\begin{proof}
A symmetric rank-one matrix is $\pm zz^T$. Both signs give the two affine relations. For the negative sign we would have $r_{ij}^{-A}=1+s_is_j$. As $A>0$, termwise comparison yields
\[
 0=\sum_{i<j}z_i z_j r_{ij}^2
 \le\sum_{i<j}z_i z_j=-\tfrac12\sum_i z_i^2<0 .
\]
Indeed the first sum expands to $(\sum_i z_i)(\sum_i z_i|q_i|^2)-|\sum_i z_i q_i|^2=0$. The remaining sign gives the claimed distances.
\end{proof}

\section{A rank-one obstruction in the plane}\label{planar}
\begin{lemma}\label{lens}
Let two unit disks have centers at distance greater than one. The part of their intersection on either side of the line of centers, including the line itself, has diameter at most one.
\end{lemma}
\begin{proof}
Put the centers at $(\pm h,0)$ with $h>1/2$. The intersection satisfies $(|x|+h)^2+y^2\le1$, hence lies in the corresponding lens for $h=1/2$. Each interior point of the upper half of this lens is a convex combination of the endpoints of a chord. Points on the base are convex combinations of its endpoints. By convexity of distance in each variable it thus suffices to consider points on the two boundary arcs. Each arc subtends an angle $\pi/3$, so two points on the same arc are at distance at most one. For opposite arcs take $(-1/2+\cos u,\sin u)$ and $(1/2-\cos v,\sin v)$ with $0\le u,v\le\pi/3$. Their squared distance is
\[
 3+2\cos(u+v)-2(\cos u+\cos v)\le1,
\]
since $\cos((u+v)/2)\le\cos((u-v)/2)$. The lower half follows by reflection.
\end{proof}

\begin{prop}\label{obstruction}
A noncollinear planar central configuration with rank-one stress \eqref{omega} has at most four bodies.
\end{prop}
\begin{proof}
Use Lemma~\ref{sign}. Both sign classes are nonempty. Their convex hulls intersect because the positive and negative parts of the affine relation give the same convex combination after normalization.

\emph{A zero entry.} The points whose stress coordinates are nonzero lie on the unit circle about the body with zero coordinate. Neither sign class can be a singleton, by strict convexity of the disk and the intersection of the convex hulls. Two positive points have shorter angular separation $\delta>\pi/3$. A negative point must be within angular distance strictly less than $\pi/3$ of both. This forces $\delta<2\pi/3$. The common open arc has length $2\pi/3-\delta<\pi/3$, so it cannot contain two negative points. This excludes even one zero entry.

\emph{Both classes have at least two members.} Choose two positive points as the disk centers of Lemma~\ref{lens}. All negative points belong to the lens and have mutual distances greater than one. There are at most two. Interchanging the classes gives the same bound for the positive points.

\emph{One class has a single member.} Reverse all signs if necessary and denote the unique negative point by $o$. Among the positive points choose $P=q_i$ with the smallest $s_i$ and put $r=|P-o|$. Monotonicity of the distance formula gives
\[
 |q_j-o|\le r<1,\qquad
 |q_j-q_k|\ge\max\{|P-q_j|,|P-q_k|\}
\]
for distinct other positive points $q_j,q_k$. Write $q_j=P+\ell_j u_j$ with $|u_j|=1$, $\ell_j>1$. The first inequality gives $u_j\cdot(o-P)/r\ge\ell_j/(2r)>1/2$. Thus all these rays lie in an open angle of width $2\pi/3$. The other inequality gives $u_j\cdot u_k\le1/2$ by the cosine law, so their separation is at least $\pi/3$. At most two rays fit. Including $P,o$ gives at most four points.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{vert}]
Rank zero would make all pairwise distances one. Taking five points, the Gram matrix of the four differences from the first would have diagonal $1$ and off-diagonal $1/2$, hence rank four. This is impossible in the plane. Proposition~\ref{obstruction} excludes rank one. For $n=5$ the upper bound \eqref{rank} gives equality, and \eqref{defect} proves the kernel assertion.
\end{proof}

\subsection*{Scope of the geometric argument}
Albouy and Fernandes~\cite[Prop.~4.9]{AF24} attribute the Newtonian five-body case with a zero stress coordinate to \'Alvarez-Ram\'irez, Santos and Vidal. For a central configuration of four bodies on a circle and a fifth at its center, their decomposition \cite[\S6, Lemma~4 and Thm.~7, pp.~284--286]{ASV13} gives rank two when $a=-A/2\le-1$. Both rank-one terms have nonzero coefficients. The two defining vectors are independent because one has zero central coordinate and the other has central coordinate equal to the sum of the four outer masses. The arc argument above treats any number of zero coordinates for every $A>0$.

The Newtonian proof in \cite[Props.~5.1--5.4]{AF24} also compares the distance order with the affine dependence. In particular, the order for four positive entries and one negative entry in Proposition~5.4 persists for every $A>0$. Our half-lens and angle bounds bypass the quadrilateral cases and the sign tables A1--A3 of \cite[\S5]{AF24}. They require no choice of cyclic order or convex hull type.

The equal-mass square attains the four-point bound by \eqref{rank} and its two distinct distances. For $n\ge6$, ranks between $2$ and $n-4$ could still give a vertical degeneracy. For example, the two regular polygons of Moeckel and Sim\'o~\cite[p.~986]{MS95} give a Newtonian bifurcation with $2\cdot473$ bodies. For a different sufficient condition for rank $n-3$, see Dias~\cite[Cor.~7.12]{Dia26}, which assumes strict convexity and the MacMillan--Bartky sign condition. In that notation $\Omega=-DSD$. The role of rank loss as a necessary condition for a limit from higher dimension is discussed in \cite[Prop.~8.5 and Rem.~8.6]{Dia26}.

\section{Reflection in affine dimension three}\label{space}
\subsection*{The known cases}
In a convex spatial five-body configuration with a specified diagonal, \cite[Thm.~6.1]{AFS08} gives an equivalence between equality of the two endpoint masses and symmetry across the plane of the other three bodies. The theorem applies for $a=-A/2<0$ and covers either choice of diagonal when four points are coplanar.

At $A=3$ even the single transposition in Theorem~\ref{sym} can be read off from the four types in \cite[Thm.~1, \S6.1 and Figs.~1--4]{MZ20}. In the triangular bipyramid, reflection across the base interchanges the apices. In the square pyramid, the plane through the apex and a base diagonal interchanges the other two vertices. Both the regular tetrahedron with its center and the perturbed tetrahedron with an interior body have a reflection by the classification. This reflection fixes the unique interior body. Swapping two pairs of vertices would make opposite edges parallel, since both would be perpendicular to the mirror. That would make the four vertices coplanar. Thus exactly one pair is exchanged in these cases as well.

Other work varies a mass. Santos~\cite[\S3.2, Thm.~3.1]{San04} proved symmetry for four sufficiently small equal masses with a unit mass in their convex hull. \'Alvarez-Ram\'irez, Corbera and Llibre~\cite{ACL16} studied numerical continuation in the fifth mass. We keep all masses equal and vary the exponent.

\subsection*{The row equations}
In affine dimension three, \eqref{rank} bounds the rank by one. The Gram matrix in the proof of Theorem~\ref{vert} excludes rank zero here as well. For five unit masses, write $\Omega=zz^T$ as in Lemma~\ref{sign}. Put $\alpha=2/A>0$ and $f(u)=(1-u)^{-\alpha}$ for $u<1$. Then
\[
 \sum_i z_i=0,\qquad \sum_i z_iq_i=0,\qquad
 r_{ij}^2=f(z_i z_j)\quad(i\ne j).
\]
Only products with distinct indices must lie below one. Expanding the squares gives a common value for the five rows,
\begin{equation}\label{row}
 \sum_{j\ne i}z_j f(z_i z_j)
 =\sum_{j=1}^5 z_j|q_i-q_j|^2
 =\sum_{j=1}^5 z_j|q_j|^2=:\mu .
\end{equation}
The diagonal term in the middle sum vanishes geometrically. No value of $f(z_i^2)$ is needed.

\subsection*{Three or four entries of one sign}
Write $f[u,v]=(f(u)-f(v))/(u-v)$ and $f[u,v,w]=(f[u,v]-f[v,w])/(u-w)$, with continuous extension at repeated arguments. For every $\alpha>0$ the first three derivatives of $f$ are positive on $(-\infty,1)$. In particular the second divided difference is positive and increasing in each argument. Indeed, integrating twice gives
\[
 f[u,v,w]=\int_0^1\int_0^{1-t}
      f''\big(tu+sv+(1-t-s)w\big)\,\dd s\,\dd t .
\]
The formula also shows the symmetry in the three nodes.

\begin{proof}[Proof of Theorem~\ref{sym}]
Suppose the five entries of $z$ are distinct. Since they sum to zero, both signs occur. At most one entry vanishes. We may change $z$ to $-z$, which changes $\mu$ to $-\mu$ in \eqref{row}.

If either sign occurs at least three times, make this sign positive. Let $a>b>c>0$ be the three largest entries, with indices $i,k,\ell$. Subtract rows $i$ and $k$. Their mutual terms give $(b-a)f(ab)$, so
\begin{equation}\label{pair}
 f(ab)=\sum_{j\ne i,k} z_j^2 f[az_j,bz_j].
\end{equation}
Subtract the analogous equation for $a,c$ and divide by $b-c$. The terms at $\ell$ in the first sum and $k$ in the second give the fraction on the left in
\begin{equation}\label{triple}
 a f[ab,ac]+\frac{b^2 f[ab,bc]-c^2 f[ac,bc]}{b-c}
      =\sum_{j\notin\{i,k,\ell\}} z_j^3 f[az_j,bz_j,cz_j].
\end{equation}
We retain the entire fraction. Since $f[ab,bc]-f[ac,bc]=a(b-c)f[ab,ac,bc]$, the left side is
\[
 a f[ab,ac]+(b+c)f[ab,bc]+ac^2 f[ab,ac,bc].
\]
The first two terms are strictly positive. On the right of \eqref{triple} a zero entry contributes nothing and each negative entry contributes a negative term. Only one further positive entry $e$ is possible, since there are five bodies and at least one negative entry. If it occurs, $e<c$ and
\[
 ae\le ab,\qquad be\le ac,\qquad ce\le bc,\qquad e^3\le ac^2.
\]
Monotonicity in the three nodes gives
\[
 e^3 f[ae,be,ce]\le ac^2 f[ab,ac,bc].
\]
Thus even this contribution cannot balance the left side. This excludes both three and four positive entries, including the case with a zero.

\medskip
\noindent\emph{Two entries of each sign.} The remaining entries must be $a>b>0$, $-u_1,-u_2<0$ and zero. Subtracting the two positive rows and using balance gives
\begin{equation}\label{two}
 (a-b)f(ab)=\sum_{j=1}^2 u_j\big(f(-bu_j)-f(-au_j)\big),
 \qquad u_1+u_2=a+b .
\end{equation}
Set $t=b/a\in(0,1)$. For $u>0$, concavity of the logarithm gives
\[
 \log(1+bu)=\log\big((1-t)+t(1+au)\big)\ge t\log(1+au).
\]
Putting $v=(1+au)^{-\alpha}\in(0,1)$ therefore yields
\[
 f(-bu)-f(-au)\le v^t-v
 \le (1-t)t^{t/(1-t)}
 <\frac{1-t}{1+t}=\frac{a-b}{a+b}.
\]
The maximum occurs at $v=t^{1/(1-t)}$, and the strict bound follows from $-t\log t/(1-t)\ge t>\log(1+t)$. Thus the right side of \eqref{two} is less than $a-b$, whereas the left side exceeds $a-b$ since $0<ab<1$.

It follows that $z_i=z_k$ for some distinct $i,k$. Every other point is equidistant from $q_i$ and $q_k$ and hence lies in their perpendicular bisector plane. Reflection across this plane interchanges the pair and fixes the other three points. It also fixes the center of mass, so it is a reflection in our centered coordinates.
\end{proof}

\section{Planar continuation near the Newtonian exponent}\label{planecont}

\begin{proof}[Proof of Corollary~\ref{near}]
We use two facts from the computer-assisted Newtonian proof. The complete list in \cite[Thm.~1]{MZ19} is finite up to shape and every member has a reflection. Consequently there are only finitely many normalized, labeled $SO(2)$ orbits, since a shape splits into at most $2\cdot5!$ such orbits.

The second input is nondegeneracy modulo rotations, meaning that the full planar derivative has rank $2n-1$ \cite[\S5.1, Def.~2]{MZ19}. The Krawczyk test gives nondegeneracy for the reduced solutions \cite[\S5.2, p.~17]{MZ19}. To pass to the full system, \cite[Thm.~14, pp.~16--17]{MZ19} also requires $x_k\ne x_n$. In \cite[\S5.2, (39)--(40)]{MZ19}, the choice $k=n-1$ and $y_k=0$ places body $k$ on the horizontal axis. The computation in \cite[\S6.1, (45)--(46)]{MZ19} chooses a farthest body on the positive half of that axis. There the indices start at zero, so the same body has index $n-2$. In the original indexing, $x_k=x_n$ would put the last body farther from the origin or make it coincide with body~$k$. Thus the extra hypothesis holds. Passing from total mass one to unit masses multiplies both sides of \eqref{cc} by five and preserves the derivative rank.

\emph{Collinear configurations.} For $A>1$, order the five positions $s_1<\dots<s_5$ on the centered line. On this convex chamber $\Phi_A$ has positive definite Hessian, since its quadratic term is positive definite and $U_A''(r)=(A-1)r^{-A}>0$. The transformation $s_i\mapsto-s_{6-i}$ preserves the chamber and the function. Uniqueness of a critical point, whenever it exists, gives $s_i=-s_{6-i}$. This is a reflection about the origin within the line. Its extension to the plane by reflection across the perpendicular line through the origin exchanges the same labels.

\emph{Local continuation.} Take a representative $Q$ of any of the Newtonian orbits, including the collinear ones. Work in the centered space $V=\{q\in(\R^2)^5:\sum_i q_i=0\}$ with its Euclidean metric. Let $J$ rotate each planar component through $\pi/2$ and set $S=(JQ)^\perp\cap V$. The orbit meets the slice $Q+S$ transversely. Write $P_S$ for orthogonal projection in $V$ and take the gradient on $V$. On this slice solve
\[
 P_S\nabla\Phi_A(q)=0 .
\]
At $A=3$ the Hessian on $V$ is symmetric with kernel $\R JQ$. Its restriction to $S$ is invertible. The implicit function theorem therefore gives a unique local solution $q(A)$ near $Q$. This solves the full centered equations. Indeed its gradient is parallel to $JQ$, whereas rotation invariance gives
\[
 \langle\nabla\Phi_A(q),Jq\rangle=0,\qquad
 \langle JQ,Jq\rangle\longrightarrow\|Q\|^2>0\quad(q\to Q).
\]
The ambient gradient is already centered on $V$ by cancellation of the pair forces.

Compose a reflecting symmetry of $Q$ with the corresponding permutation of labels to obtain an orthogonal operator $T$ on $V$ fixing $Q$. It sends $JQ$ to $-JQ$ and preserves the slice. Since the masses are equal, $T$ preserves $\Phi_A$ for every $A$. Local uniqueness gives $Tq(A)=q(A)$. Thus the reflection persists. Nearby labeled configurations can be rotated into the slice because the derivative of the slice condition along the orbit at $Q$ is $\|JQ\|^2$. For a collinear solution the chamber argument supplies the required symmetry within its affine span.

\emph{Compactness.} Suppose $A_\nu\to3$ and the shortest distance $\delta_\nu$ in a sequence of normalized configurations tends to zero. Pass to a subsequence on which a shortest pair is fixed and all ratios $r_{ij}^{(\nu)}/\delta_\nu$ have limits in $[1,\infty]$ for $i\ne j$. Declare distinct indices equivalent when their ratio stays bounded. Together with equality this defines an equivalence relation by the triangle inequality. Let $C$ be the class containing the chosen pair. Fix $k\in C$. The points
\[
 p_i^{(\nu)}=(q_i^{(\nu)}-q_k^{(\nu)})/\delta_\nu
 \qquad(i\in C)
\]
are bounded. After one more subsequence they converge to points $p_i$ with mutual distances at least one.

Subtract equations \eqref{cc} for two members of $C$ and multiply by $\delta_\nu^{A_\nu-1}$. The term from $M(q_i^{(\nu)}-q_k^{(\nu)})$ is $O(\delta_\nu^{A_\nu})$. For $i\in C$ and $j\notin C$ the norm of the scaled pair term is $(\delta_\nu/r_{ij}^{(\nu)})^{A_\nu-1}=o(1)$ since $A_\nu-1$ stays bounded away from zero. The internal sums consequently have a common limit independent of $i$,
\[
 F_i=\sum_{j\in C\setminus\{i\}}\frac{p_i-p_j}{|p_i-p_j|^3}.
\]
Their sum is zero by pairwise cancellation, so all $F_i=0$. This contradicts
\[
 \sum_{i\in C}p_i\cdot F_i
   =\sum_{\substack{i<j\\i,j\in C}}\frac{1}{|p_i-p_j|}>0 .
\]
We thus have a uniform positive lower bound on distances for $A$ near $3$. Equation~\eqref{cc} now bounds the positions uniformly by $M|q_i|\le\sum_{j\ne i}m_j r_{ij}^{1-A}$. A sequence outside all the continued orbits with $A_\nu\to3$ would have a subsequence converging to a collision-free Newtonian configuration. A rotation would bring it into one of the finitely many slice neighborhoods, contradicting local uniqueness. This proves the corollary.
\end{proof}

In affine dimension four, \eqref{rank} forces zero stress and hence a regular simplex. Together with the ordered chamber argument, the two Newtonian classifications \cite{MZ19,MZ20} thus give the affirmative answer to Problem~13 in all affine dimensions. Theorem~\ref{sym} gives a single transposition in affine dimension three for every $A>0$. In the plane Corollary~\ref{near} gives reflection only in a neighborhood of the Newtonian exponent. Theorem~\ref{vert} addresses the separate vertical question for noncollinear planar configurations and does not require equal masses.

\section*{Acknowledgements}
\begin{sloppypar}
The first named author is partially supported by the National Key Research and Development Program of China (NKPs) [Grant Number 2024YFA1013201], the Natural Science Foundation of Chongqing (NSFCQ) [Grant Number \mbox{CSTB2024NSCQ-LZX0040}], and the Special Project of Chongqing Municipal Science and Technology Bureau [Grant Number 2025CCZ015].

\par\bigskip
\noindent\textbf{Declaration of AI use}\par\nobreak\smallskip

This manuscript was prepared and revised with the assistance of OpenAI's Codex, including help with proof analysis, mathematical exposition, notation, reference checking, and typesetting. The authors take full responsibility for the content.
\end{sloppypar}

\urlstyle{same}

\end{document}